\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Eight segments in space]{The maximum hull volume of eight\\ connected unit segments in space}
\begin{abstract}
For eight connected segments in three-space we give a sharp
volume bound in terms of the sum of their squared lengths.
For eight unit segments the maximum is $32(1+\sqrt2)/(9\sqrt3)$
and is attained by an injective convex polygonal helix. The same
existence assertion holds in an explicit range of unequal
lengths. A three-term minor identity allows an exact sign
enumeration to discard most of the $2^{55}$ normalized assignments
before testing the volume bound.
\end{abstract}
\maketitle

\section{Introduction}

For positive lengths $l_0,\ldots,l_7$ let $M(l)$ denote the largest
volume of the convex hull of a connected system of eight segments
of the prescribed lengths in $\mathbb R^3$. Write $C(l)$ for the
maximum over injective nonnegative convex polygonal arcs with
these successive lengths. Nonnegative convexity means that the
affine determinants on increasing quadruples of vertices are
nonnegative, with at least one positive. The value $C(l)$ is
independent of the order \cite{S,C}. Gori \cite[Conjecture 1.9]{G}
asks if one can always attain the unrestricted maximum by such
an arc. See also \cite[Section II.4]{K}.

Put $R^2=\sum_i l_i^2/8$, $P=\prod_i l_i$ and
\[
 B=8\cot^2(\pi/8)=24+16\sqrt2,\qquad b=233/5 .
\]
The strict comparison $B>b$ follows by squaring $16\sqrt2>113/5$.

\begin{theorem}\label{main}
For eight segments in space one has
\begin{equation}\label{upper}
 6M(l)\le\max\left\{6C(l),\,(8R^2/3)^{3/2}\sqrt b\right\}
 \le(8R^2/3)^{3/2}\sqrt B .
\end{equation}
Equality in the outer bound holds for equal lengths. In particular
$M(l)=C(l)$ if
\begin{equation}\label{range}
 (P/R^8)^{3/4}\ge b/B .
\end{equation}
\end{theorem}

The geometric part of the proof is a projection argument. For
a branching tree it already discards ten determinants. The
remaining difficulty is a path with increasing step determinants
of both signs. The interval recursion for seven segments in
\cite{S} would have to accommodate fifty-six signs here. We
combine it with a consistency check on determinants before doing
the matrix tests. This check uses only a necessary condition
for realizability.

\section{Projection and contraction}

First we give the reduction for arbitrary connected systems.
Choose a spanning tree in the intersection graph of the segments.
Mark a meeting point on the two segments for each adjacency,
using a parameter in $[0,1]$ on each segment. At fixed directions,
varying one parameter translates one side of a cut as a whole.
The hull volume is convex in the parameter. Indeed the projection
perpendicular to the translation stays fixed. Over each projected
point the upper and lower heights are extrema of affine functions
of the parameter, indexed by the fixed set of convex combinations
of projected endpoints giving that point. Integrating the convex
difference proves the claim. Each parameter can therefore be
moved to a maximizing endpoint. This yields a tree of eight
segments joined at endpoints, possibly with additional incidences.

Use the edge matrix $A=[a_0\ \cdots\ a_7]$ and write
$D_{ijk}=\det(a_i,a_j,a_k)$. Remove a leaf edge $k$. The loss
in six times hull volume is at most $2l_k$ times the area of
the remaining hull projected onto $a_k^\perp$. More generally,
adjoining $p+v$ to a polytope containing $p$ in dimension $m$
adds at most $\|v\|/m$ times the volume of the projection
perpendicular to $v$. Sum pyramids over visible facets, bounding
heights by the positive outward normal components of $v$.
The facets facing the direction project with disjoint interiors.
Approximation handles lower-dimensional polytopes.

Apply the same estimate in the plane, removing leaves $j$ of
the projected tree. Each projected width is realized by two
remaining vertices. Their difference is given by the path $J$
joining them. Including the factor $2l_k$, each group therefore
contributes at most
\begin{equation}\label{group}
 \left|\sum_{i\in J}\epsilon_i D_{ijk}\right|,
\end{equation}
where $\epsilon_i$ orients the edge along that path.
Each spatial removal starts a new planar order. Before restricting
to $J$, every triple belongs to one group, indexed by its first
spatial removal and then its first planar removal.

If the tree branches, retain three incident edges and prune from
the outside, preserving them as long as possible in each order.
Every pair among the other five edges specifies a group with
the tripod intact. No simple path covers all three tripod edges,
so this loses at least one determinant per pair. The ten losses
are distinct. At most forty-six absolute determinants remain.

For a path take all steps forward in traversal order. Removing
end edges in each dimension leaves an interval of indices.
Sorting $(i,j,k)$ in \eqref{group} has constant parity throughout
that interval, and the path $J$ is traversed in one sense.
Consequently a group contributes at most the larger of the total
positive mass and absolute negative mass of its increasing
determinants. In each group containing both signs, we can bound
the result by checking both choices of which sign class to drop.

A retained sum of absolute determinants is an evaluation on the
rows of $A$ of an alternating three-form $F$ whose increasing
coefficients $c_{ijk}$ are the retained signs, with zeros for
dropped terms. Its comass $\|F\|_*$ is its largest absolute value
on an orthonormal triple. Orthogonalization gives
\begin{equation}\label{trace}
 |F(A)|\le\sqrt{\det(AA^t)}\,\|F\|_*
 \le (8R^2/3)^{3/2}\|F\|_* .
\end{equation}
If the support has size at most forty-six, Cauchy--Schwarz and
Cauchy--Binet give $\|F\|_*^2\le46$. Otherwise form
\[
 G_{ij}=\sum_{k<m} c_{ikm}c_{jkm}
\]
by alternating extension. It suffices that at most two eigenvalues
of $G$ exceed $b$. Every three-space then contains a unit vector
$u$ in the span of the eigenvectors of eigenvalue at most $b$.
Complete $u$ to an orthonormal basis $u,v,w$ of the three-space.
Pairing the contraction by $u$ with $v\wedge w$ shows
$|F(u,v,w)|^2\le u^tGu\le b$.

\section{Signs and end removals}

\begin{lemma}\label{cert}
Suppose the fifty-six increasing determinants of a spatial
eight-step path are nonzero and have both signs. There is a
scheme of end removals such that every retained form either
has at most forty-six terms or passes the preceding matrix test.
\end{lemma}

\begin{proof}[Computer-assisted proof]
Index the triples lexicographically from zero. The bit of a
triple is one for negative sign and zero for positive. Fix bit
$55$ to zero by simultaneous sign reversal. The source file
\texttt{item20\_eight.cpp} checks all remaining assignments by
the following recursion, assigning bits from high to low.

For each index $i$ and four other indices $a<b<c<d$, the
three-term identity is
\[
 D_{iab}D_{icd}-D_{iac}D_{ibd}+D_{iad}D_{ibc}=0 .
\]
It is the planar determinant identity after quotienting by
the direction $a_i$, or follows by expansion. Sorting each triple
introduces the same combined parity in all three products,
since the same four indices pass $i$ in total. Thus if $x,y,z$
are the three XORs of the paired bits, $x=z\ne y$ is impossible.
We check each relation as soon as its lowest bit has been assigned,
and discard the whole branch on failure.

For a remaining interval $I$, let $m(I,j,k)$ be the smaller
of the two counts of assigned signs on the triples formed by
$i\in I$ and the removed ends $j,k$. This bounds omissions
from below under any completion. With $\partial I$ denoting
the two ends compute
\[
 D_k(I)=\max_{j\in\partial I}\{m(I-j,j,k)+D_k(I-j)\},
 \quad
 S(I)=\max_{k\in\partial I}\{D_k(I-k)+S(I-k)\}.
\]
Here $I-j$ removes end $j$. The initial values are zero for
interval sizes at most two and three respectively, since a
single-term group costs zero. The recurrence reconstructs a
scheme by choosing the maximizing end at each step. A score
of ten at the root interval suffices to prune by support size.
An early exit when a subproblem already reaches ten is valid
because the other contributions are nonnegative.

For a surviving nonconstant complete assignment reconstruct
the maximizing choices. Each mixed group costs at least one,
so there are at most nine. Try both ways to discard a sign class
independently in every mixed group. If fewer than ten terms are
dropped, use Newton's identities for the coefficients of
$\det(tI-H)$ with $H=5G-233I$,
\[
 p_0=1,\qquad p_k=-\frac1k\sum_{j=1}^k p_{k-j}\operatorname{tr}(H^j).
\]
At most two sign changes after omitting zero coefficients suffice
by Descartes' rule. Exact divisions are checked. Absolute row
sums of $H$ are at most $233+7\cdot5\binom62=758$.
Thus $|p_j|\le\binom8j758^j$ by the eigenvalue bound, and
partial sums in Newton's identities through degree eight are
bounded by $8\cdot2^8\cdot758^8<2^{127}$. The matrix calculation
uses signed 128-bit integers.

Resolve ties first to the left. On failure try the remaining
rules numbered one through three, with bit zero choosing right
in the planar recursion and bit one choosing right in the
spatial recursion. One fixed rule must work for all retention
choices of the word. The recorded counts include tests made
during retries.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\
\midrule
Excluded by minor identities & $35\,923\,769\,316\,342\,952$\\
Excluded by support pruning & $105\,027\,702\,467\,773$\\
Nodes reaching the interval test & $12\,018\,843$\\
Survivors at $0$ through $4$ & $1,\ 8,\ 36,\ 144,\ 517$\\
Survivors at $5$ through $9$ & $1679,\ 5064,\ 14256,\ 37496,\ 94042$\\
Words using retries & $66$\\
Settled by support size & $25\,316\,344$\\
Matrix tests & $2\,898\,213$\\
\bottomrule
\end{tabular}
\end{center}

The first two counts include all completions below each pruned
node and, together with the survivors, sum to $2^{55}$. Only
the all-positive word has score zero. Every nonconstant survivor
passes the test.
\end{proof}

\section{The sharp example}

\begin{proof}[Proof of Theorem~\ref{main}]
The projection argument, Lemma~\ref{cert} and \eqref{trace}
give the bound $(8R^2/3)^{3/2}\sqrt b$ on six times the volume
of every branching tree or mixed-sign path. The estimates extend
by continuity to degenerate configurations of these types, since
two strict opposite signs persist under small perturbations.
For one weak sign the absolute sum of determinants equals the
absolute signed sum, which is bounded by $6C(l)$ by \cite{S}.
The order of steps is immaterial. This proves the first part
of \eqref{upper}.

For the second part, the scalar comparison for convex spatial
arcs \cite[Theorem 1]{S} at the constant scale
$r_i=\sqrt{8/3}\,R$ gives $6C(l)\le(8R^2/3)^{3/2}\sqrt B$.
For unit lengths the convex polygonal extremum of Nudel'man
\cite{N} is realized by the directions
\[
 a_j=\frac1{\sqrt3}\left(1,\sqrt2\cos(j\pi/4),
                  \sqrt2\sin(j\pi/4)\right),\qquad 0\le j<8 .
\]
Their increasing determinants are positive by cyclic order
on the circle. The path is injective by its first coordinate.
The signed determinant sum equals six times the hull volume
\cite[Theorem 1.3]{G} and gives $(8/3)^{3/2}\sqrt B$ by the
equal-length formula in \cite{S}. This proves sharpness.

Scaling step $j$ by $l_j$ preserves injectivity and convexity,
since every increasing affine vertex determinant expands into
a positive sum of increasing step determinants. Normalize the
unit determinants to weights summing to one. Cyclic symmetry
gives combined weight $3/8$ at each index. Weighted
arithmetic--geometric means on the triple products give
$6C(l)\ge(8/3)^{3/2}\sqrt B\,P^{3/8}$.
Condition \eqref{range} makes this at least the second term
in the maximum in \eqref{upper}.
\end{proof}

For lengths outside the stated range, \eqref{upper} can still
be applied with the optimized value of $C(l)$.

\medskip
\noindent\textit{Verification.}
The Lean file \texttt{Item20Eight.lean} verifies the determinant
identity, the forbidden sign pattern, the strict comparison of
the constants and the integer bound. The exhaustive test runs
separately in C++. The projection and spectral arguments are
written proofs.

\paragraph{Reproduction.} The C++17 program is available in the \href{https://github.com/pragyaangaur/discrete-geometry/blob/157a0e17dcf9bb44ddcbc8b9b6ddd0081a180ecc/results/code/item20_eight.cpp}{source repository}. Compile with assertions enabled.

\end{document}